\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[letterpaper,margin=1.15in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The First Two Rank Drops under a Norm Error and a Divisible Error},pdfauthor={Junho Yeo},pdfsubject={Arithmetic tensor geometry, dyadic matrix approximation and rank; preprint v1.1},pdfkeywords={arithmetic tensor geometry, low-rank approximation, dyadic matrices, Frobenius norm, determinant divisibility, Lean 4}}

\newtheorem{theorem}{Theorem}
\newtheorem{principal}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\DeclareMathOperator{\rank}{rank}
\newcommand{\clink}[2]{\href{https://arxiv.org/abs/#1}{#2}}
\newcommand{\dlink}[2]{\href{https://doi.org/#1}{#2}}

\begin{document}

\title[The first two rank drops under two errors]{The First Two Rank Drops under a Norm Error\\ and a Divisible Error}
\author{Junho Yeo}
\address{Independent Researcher}
\email{\href{mailto:i@junho.io}{i@junho.io}}
\urladdr{\url{https://orcid.org/0009-0005-7827-6941}}
\date{22 December 2026}
\thanks{Preprint, v1.1. Copyright 2026 Junho Yeo. Article:
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Original code: \href{https://opensource.org/license/mit}{MIT}}

\begin{abstract}
We determine the least Frobenius error required to reduce the rank
of the identity matrix by one or two in the two-error model of
arithmetic tensor geometry introduced by OpenAI.
For positive integers $b,q$ and $1\le k\le n$, let $E_k$ be the
minimum of $\lVert Z-2^qK-I_n\rVert_F$ over $n\times n$ matrices
$Z$ and $K$ such that $2^bZ$ and $K$ are integral and
$\operatorname{rank} Z\le n-k$. Put $t=\lceil q/b\rceil$.
For $k=1,2$ we prove that $4^b E_k^2\ge k\min\{t,4^b\}$, with
equality if and only if $n\ge k(t+1)$ or $t\ge4^b$.
For arbitrary $k$, if $Z-2^qK$ is nonsingular, the squared error is
at least $kt/4^b$. Equality holds precisely when the scaled residual
$2^b(Z-2^qK-I_n)$ consists of $k$ vertex-disjoint signed paths of
length $t$. We give an exact finite recurrence for $E_k$ in every
dimension and determine the limit of $E_1$ as $b$ tends to infinity
with $n$ and $q-b(n-1)>0$ fixed. The main results are formalized in
Lean~4.
\end{abstract}
\maketitle

\section{The first loss of rank}

The Frobenius distance from the identity to the singular matrices is
one. Indeed, a unit kernel vector witnesses a distance of at least one,
and deleting a diagonal entry attains it. This changes if one measures
rank before subtracting multiples of a fixed integer and distance
afterwards. Consider the transpose of the block in \cite[Theorem~4b]{pull2}:
\[
 Z=\begin{pmatrix}
 1&-1/4&0\\ 0&1&-1/4\\ -16&0&1
 \end{pmatrix},
 \qquad
 B=\begin{pmatrix}
 1&-1/4&0\\ 0&1&-1/4\\ 0&0&1
 \end{pmatrix}.
\]
The vector $(1,4,16)^{\mathsf T}$ lies in the kernel of $Z$.
Removing the multiple of $16$ in the lower left corner gives $B$,
whose distance from the identity is $\sqrt{2}/4$. We show that even
with arbitrarily many additional coordinates and arbitrary multiples
of $16$ in every entry, no singular matrix on the quarter grid does better.

For positive integers $n,b,q$, write $d=2^b$ and $M=2^q$.
We take ranks over $\R$ and require $Z$ to have entries in $d^{-1}\Z$.
For an arbitrary $K\in\Z^{n\times n}$ set $B=Z-MK$. We measure
the \emph{absolute} error $\norm{B-I_n}_F$, where
$\norm{U}_F^2=\sum_{i,j}U_{ij}^2$. Define
\begin{equation}\label{eq:model}
 E_k(n;b,q)=
 \min_{\substack{dZ,\,K\in\Z^{n\times n}\\ \rank Z\le n-k}}
       \norm{Z-MK-I_n}_F,\qquad 1\le k\le n .
\end{equation}
The minimum exists: the zero matrix is feasible, and the squared
errors are nonnegative integer multiples of $d^{-2}$.
The rank restriction is on $Z$ alone.

\begin{principal}\label{thm:first}
Put $t=\lceil q/b\rceil$. If $n\ge t+1$, then
\[
 E_1(n;b,q)=\min\{1,\sqrt t/d\}.
\]
\end{principal}

\begin{principal}\label{thm:all}
For every $1\le k\le n$,
\[
 E_k(n;b,q)\ \ge\ \min\{1,\sqrt{\lceil kq/b\rceil}/d\}.
\]
\end{principal}

The proof of Theorem~\ref{thm:all} uses the error in each row to bound a determinant.
Below unit error we obtain a nonzero multiple of $2^{kq}$ of absolute
value less than $2d^m$, where $m$ is the squared error in grid units.
The next result distinguishes rounding the cost of each lost direction from rounding
their total cost. Write
\[
  F_k=d^2 E_k(n;b,q)^2,\qquad A=d(B-I_n),\qquad
  m=\sum_{i,j} A_{ij}^2,\qquad N=dM .
\]
A signed path of length $t$ means $t$ entries of $A$, each $1$ or
$-1$, in the positions $(i_0,i_1),\ldots,(i_{t-1},i_t)$ for distinct
$i_0,\ldots,i_t$.

\begin{principal}\label{thm:paths}
For any feasible pair with $B$ nonsingular one has $m\ge kt$.
The attainable error matrices with $B$ nonsingular and $m=kt$
are precisely the unions of $k$ vertex-disjoint signed paths of length
$t$, with zero entries elsewhere. In general,
\[
 F_k\ge\min\{d^2,kt\}.
\]
For $k=1$ equality holds exactly when $t\ge d^2$ or $n\ge t+1$.
For $k\ge2$ equality holds exactly when $kt\le d^2$ and
$n\ge k(t+1)$. Equality in Theorem~\ref{thm:all} for $k\ge2$
holds if and only if these two conditions hold and
$\lceil kq/b\rceil=kt$.
\end{principal}

For example, $n=6$, $b=2$, $q=3$ give $F_2=4$, whereas
Theorem~\ref{thm:all} gives only $F_2\ge3$. We give a second,
short proof of this example, valid for an entire range of precisions,
in Section~\ref{sec:levels}. For $n\le t$ we give a finite
characterization, an explicit two-square test in dimension two and
a sharp limit in Section~\ref{sec:small}. For the second loss, Theorem~\ref{thm:second} in
Section~\ref{sec:two-loss} gives the sharper bound
$F_2\ge2\min\{t,d^2\}$, with equality exactly when
$n\ge2(t+1)$ or $t\ge d^2$. This covers also singular corrected matrices.
Section~\ref{sec:frames} gives an exact finite recurrence for every
$n,b,q,k$, including the cases where our bounds do not match.

\subsection*{Earlier results and the converse question}
The model \eqref{eq:model} is the identity case of the two-error
flattening problem in \cite[Theorem~2.1]{atg}. For comparison, let
$R(\epsilon)$ denote the minimum raw rank at relative error at most
$\epsilon$. Then
\[
 R(\epsilon)\le n-k\quad\Longleftrightarrow\quad
 E_k(n;b,q)\le\sqrt n\,\epsilon .
\]
For $\epsilon<1/\sqrt n$ the corrected matrix is invertible, and the
full-size determinant estimate in the proof of \cite[Theorem~2.1]{atg}
gives
\begin{equation}\label{eq:old}
 2^{q(n-R)-bR}\le|\det B|\le(1+\epsilon)^n,\qquad
 R\ge\frac{n(q-\log_2(1+\epsilon))}{b+q}
\end{equation}
for a minimizing pair, with $R=R(\epsilon)$. See also
\cite[Section~4.3]{feng}, \cite[Theorem~1]{huang} and the Lean
developments \cite{hata,smith}. In particular, the projection argument
of \cite{feng,huang} accounts for the error spent on the kernel when
$B$ loses rank. For $q\le b$ and $n\ge2$, the first threshold follows
from the two-by-two example in \cite[Section~4.2]{feng} at exponent
$b$ and the observation that zero error forces full rank modulo two.

Put $g=\gcd(b,q)$ and $U_0=\min\{1/\sqrt n,2^{g/n}-1\}$.
Pullagurla \cite[Theorems~1 and 2]{pull} determines the rank
\[
 R(\epsilon)=\ceil{nq/(b+q)}
 \quad\text{for}\quad (4^g-1)^{-1/2}\le\epsilon<U_0
\]
and gives a limiting law when $n,q$ grow. The lower bound on rank
holds for all $0\le\epsilon<U_0$: a positive exponent on the left of
\eqref{eq:old} would be at least $g$. The relative threshold in
Theorem~\ref{thm:first} lies below the left endpoint, since its square
is at most $t/(nd^2)<1/d^2\le4^{-g}$.

A closer comparison is with Pullagurla's subsequent
\cite[Theorem~4b]{pull2}. For $q=(p-1)b$ and $c=\lfloor n/p\rfloor$,
the construction there uses $c$ blocks of order $p$ and has rank
$n-c$ and squared relative error $c(p-1)/(nd^2)$. The opening
example is its transpose. Even when $b\nmid q$, the same block
at exponent $q'=bt$ works here, since $2^q\mid2^{q'}$. We use
this construction with identity padding and prove the matching
obstruction at all smaller error levels in the range of
Theorem~\ref{thm:first}.

For $n=3,b=2,q=4$, \cite[Theorem~4b]{pull2} already gives
$R(1/\sqrt{24})=2$. At the preceding squared grid level $m=1$,
or $\epsilon=1/\sqrt{48}$, its lower bound gives $R\ge2$;
Theorem~\ref{thm:first} gives $R=3$. In fact, for every $n\ge t+1$
one has $nq/(b+q)\le n-1$, so even the unrelaxed bound
\eqref{eq:old} cannot force full rank at positive error in that range.
The distinction is between knowing the optimal rank at a given example
and excluding that same rank at every smaller error.

By the identity-block reduction of \cite[Corollary~3 and Section~3.3]{pull},
the relative threshold transfers to any one fixed flattening of a
product of shared indices. We make no assertion about attaining it
on several cuts at once or about planar wire costs.

\section{A determinant bound from the row errors}\label{sec:proof}

We first give the argument formalized in Lean. It uses the usual
multilinear expansion from \cite[Section~2]{atg} and
\cite[Section~3.2]{pull}, but removes the denominator on unchanged
rows and an odd factor on certain rows of cost one.

Fix a feasible pair in \eqref{eq:model} and put
\[
 A=d(B-I_n),\qquad m_i=\sum_j A_{ij}^2,\qquad m=\sum_i m_i.
\]
Then $A$ is integral and $dZ=dI_n+A+dMK$. We can assume $m<d^2$,
since otherwise the error is at least one. Under this assumption
$dI_n+A$ is nonsingular: if $Av=-dv$ for $v\ne0$, rowwise
Cauchy--Schwarz gives $d^2\norm v_2^2\le m\norm v_2^2$.

\begin{lemma}\label{lem:div}
Let $C,L$ be integral square matrices of order $n$.
If $\rank(C+ML)\le n-k$, then $M^k\mid\det C$.
\end{lemma}
\begin{proof}
Expand the determinant of $(C+ML)-ML$ by multilinearity in its rows.
A term taking $s<k$ rows from $-ML$ vanishes: replacing $s$ rows
can raise the rank by at most $s$. Every other term has a factor
$M^k$.
\end{proof}

Divide each row $i$ with $m_i=0$ by $d$ in both $dI_n+A$ and $dZ$.
The resulting matrices are $C$ and $C+ML$ for some integral $L$:
on the divided rows the correction is $MK_i$, and on the remaining
rows it is $dMK_i$. Both matrices are integral, $\det C\ne0$ and the
second matrix has the same rank as $Z$. Lemma~\ref{lem:div} gives
\begin{equation}\label{eq:div}
  2^{qk}\mid\det C.
\end{equation}
In particular, unchanged rows have become unit rows without weakening
the divisibility conclusion.

\begin{lemma}\label{lem:rows}
There is an integral matrix $X$ with $0\ne\det X$ divisible by $2^{qk}$
whose rows $X_i$ satisfy
\begin{equation}\label{eq:row}
  \norm{X_i}_2^2\le d^{2m_i}+m_i .
\end{equation}
\end{lemma}
\begin{proof}
If $m_i=0$, keep the unit row of $C$. Otherwise
\[
  \norm{C_i}_2^2=d^2+2dA_{ii}+m_i .
\]
For $m_i=1$ the only exception to \eqref{eq:row} for $C_i$ is
$A_{ii}=1$. Integrality then forces every other entry of $A_i$ to
vanish. Divide this row of $C$ by $d+1$ to make it a unit row.
Since $d+1$ is odd, this preserves \eqref{eq:div}.

If $m_i\ge2$, keep the row. Indeed $A_{ii}\le A_{ii}^2\le m_i$,
and for integers $s\ge2$ one has
\[
 d^2+2ds\le d^{2s}.
\]
At $s=2$ this follows from $d^2+4d\le4d^2\le d^4$.
At the next step the left side increases by $2d$ and the right side
at least doubles. This proves the row estimate. The only divisions
after forming $C$ have been by odd integers, so the determinant remains
nonzero and divisible by $2^{qk}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all}]
Assume $m<d^2$ as above. For $s\ge1$,
\[
 d^{2s}+s \le d^{2s}(1+s/d^2)\le d^{2s}\exp(s/d^2),
\]
and the same inequality holds at $s=0$. By Lemma~\ref{lem:rows}
and Hadamard's determinant inequality,
\begin{equation}\label{eq:final}
 2^{qk}\le|\det X|
 \le\prod_i\norm{X_i}_2
 \le d^m\exp\bigl(m/(2d^2)\bigr)<2^{bm+1}.
\end{equation}
In the last step we used $e^{1/2}<2$. The exponents are integers,
so $qk\le bm$, whence $m\ge\lceil kq/b\rceil$. The assertion follows
from $\norm{B-I_n}_F=\sqrt m/d$.
\end{proof}

\section{Attaining the first threshold}

\begin{proof}[Proof of Theorem~\ref{thm:first}]
Theorem~\ref{thm:all} with $k=1$ gives the lower bound. Deleting one
diagonal entry gives error one with $K=0$. For the other construction
use the block of \cite[Theorem~4b]{pull2} with $q'=bt$ on the first
$t+1$ coordinates. Write $e_i$ for the coordinate
vectors and set
\[
 Z=I_n-d^{-1}\sum_{i=1}^{t}e_i e_{i+1}^{\mathsf T}
              -d^t e_{t+1}e_1^{\mathsf T}.
\]
The vector $(1,d,\ldots,d^t,0,\ldots,0)^{\mathsf T}$ is in the kernel.
Deleting row and column $t+1$ leaves an upper triangular matrix with
diagonal one, so $\rank Z=n-1$. Since $bt\ge q$, the last term
is an integral multiple of $M$ and can be removed by the wrap.
The remaining $t$ errors have magnitude $1/d$, as required.
\end{proof}

When $t\ge d^2$, Theorem~\ref{thm:all} and diagonal deletion give
$E_1=1$ for every $n\ge1$, even if $n<t+1$.
At the other extreme, $q\le b$ gives $E_1=1/d$ for all $n\ge2$:
a single grid step suffices.

\section{Two levels of the kernel}\label{sec:levels}

We record an independent argument that gives an uncapped bound even
if $B$ is singular. It settles the six-dimensional example without
an enumeration and admits a direct formal proof.

\begin{proposition}\label{prop:levels}
For every $k$ one has $F_k\ge k$, and if $q>b$ then $F_k\ge2k$.
In particular, if $t\le2$ and $n\ge k(t+1)$, then $F_k=kt$.
\end{proposition}
\begin{proof}
Let $X$ have as columns $k$ integral vectors in the kernel of $dZ$
which remain independent modulo two. Such vectors come from a right
Smith basis of $dZ$. Write $x_i$ for row $i$ of $X$ and choose $k$
rows independent modulo two. Since $dZ=dI_n+A+NK$, we have
\[
 \sum_j A_{ij}x_j\equiv-dx_i\pmod N .
\]
If $m_i=0$ then $M$ divides $x_i$ entrywise. Thus each chosen row
costs at least one. If $m_i=1$, its only nonzero error is a sign in
some column $j$, so $x_j\equiv\pm d x_i\pmod N$. This row of $X$ is
even and lies outside the chosen rows. When $q>b$ it is not divisible
by $M$, because $x_i$ has an odd entry. Hence $m_j\ge1$.
Two different chosen rows of cost one cannot have the same target
$j$: cancellation of $d$ would make the two rows equal modulo two.
Each chosen row therefore costs at least two or has its own extra
row of positive cost. This proves $m\ge2k$. Disjoint copies of the
block in Theorem~\ref{thm:first} give the matching upper bounds.
\end{proof}

For $(n,b,q,k)=(6,2,3,2)$ this proves $F_2=4$, or $E_2=1/2$.
The bound in Theorem~\ref{thm:all} permits $F_2=3$. That cost would
require exactly three entries of $A$ equal to $\pm1$, giving
$2^3\binom{36}{3}=57{,}120$ cases. The independent enumeration in
the supplement is unnecessary for the proof.

\section{Support components and equality}\label{sec:support}

We now keep the full modulus $N=dM$ and work with
\[
 A=d(B-I_n),\qquad C=dI_n+A,\qquad dZ=C+NK,\qquad m=\norm A_F^2.
\]
The correction $K$ may couple different components of the support of
$A$. The following lemma lets us count the available rank deficits
separately on those components.

For an integral square matrix $C$, let $h(C)$ be the number of its
Smith factors divisible by $N$, counting every zero factor.

\begin{lemma}\label{lem:smith}
For $C$ of order $n$,
\[
 \min_{K\in\Z^{n\times n}}\rank(C+NK)=n-h(C).
\]
Moreover, $h$ is additive under direct sums.
\end{lemma}
\begin{proof}
Consider the subspace of $\mathbb F_2^n$ given by
\[
 V(C)=\{x\bmod 2:x\in\Z^n,\ Cx\equiv0\pmod N\}.
\]
Its dimension is unchanged by unimodular row and column operations.
In Smith form a diagonal entry not divisible by $N$ forces the
corresponding coordinate of $x$ to be even, since $N$ is a power of
two. The other coordinates are free. Thus $\dim V(C)=h(C)$, which
also proves additivity.

If $C+NK$ has nullity $r$, the last $r$ columns of a unimodular
right change of basis putting it in Smith form lie in its kernel.
Their reductions modulo two are independent and belong to $V(C)$,
so $r\le h(C)$. Conversely, in Smith form for $C$ we can set every
factor divisible by $N$ to zero by adding an integral multiple of
$N$. Undoing the changes of basis gives a correction of the required
form.
\end{proof}

Represent each nonzero $A_{ij}$ by $|A_{ij}|$ distinct arcs from $i$
to $j$, each carrying the sign of $A_{ij}$. Keep loops and parallel
arcs. Components are taken after forgetting the orientations.
Simultaneously permuting rows and columns puts $A$ and $C$ in block
diagonal form on these components. A vertex incident to no arc
contributes the block $(d)$ to $C$, hence contributes nothing to $h(C)$.

\begin{lemma}\label{lem:component-cost}
Let $A'$ be the block of a component containing at least one arc,
and suppose $C'=dI_v+A'$ is nonsingular, where $v$ is the order of
the block. Put $m'=\norm{A'}_F^2$ and $h=h(C')$. Then $m'\ge ht$.
Equality requires $h=1$ and the component to be a directed path of
$t$ arcs, each of weight $1$ or $-1$.
\end{lemma}
\begin{proof}
The number $e$ of arcs satisfies
\[
 v-1\le e=\sum_{i,j}|A'_{ij}|\le m'.
\]
We distinguish the two cases according as the underlying multigraph
contains a cycle or is a tree.

\smallskip\noindent
\emph{The case $e\ge v$.}
Expand $\det C'$ by permutations, expanding each entry further into
its signed arcs and, on the diagonal, the summand $d$.
Each term is specified by a collection of vertex-disjoint directed
cycles, including possible loops. Vertices outside the cycles
contribute $d$ apiece.

The selected edges have even degree at every vertex when orientations
are forgotten. Fix a spanning tree. An even edge set is determined
by its edges outside the tree: the symmetric difference of two sets
with the same restriction would be an even subgraph of a tree, hence
empty. Keeping the edge labels distinguishes all choices of parallel
arcs. There are therefore at most $2^{e-v+1}$ terms. The empty
collection contributes $d^v$, and every other term has absolute value
at most $d^{v-1}$. Thus
\[
 0<|\det C'|
 \le d^v+(2^{e-v+1}-1)d^{v-1}<2d^e.
\]
Indeed, for $s=e-v\ge0$ we have
$1+(2^{s+1}-1)/d\le 2^s+1/2<2d^s$.
Since $N^h$ divides $\det C'$, it follows that $(b+q)h\le be$.
Now $b+q>bt$, so $m'>ht$ if $h>0$, and the same strict inequality
holds if $h=0$ because the component contains an arc.

\smallskip\noindent
\emph{The case $e=v-1$.}
The arcs form an oriented tree, so the nonzero entries of $A'$ are
all $\pm1$ and $m'=v-1$. Consider the bipartite graph with a vertex
for each row and each column of $C'$ and an edge for each nonzero
entry. Contracting the $v$ diagonal edges gives the original tree.
The bipartite graph is connected and has $2v-1$ edges on $2v$
vertices, so it too is a tree.

Every square submatrix has at most one nonzero term in its determinant:
two different perfect matchings would give an alternating cycle.
Thus each nonzero minor is $\pm d^j$ for some $j\ge0$, and in
particular $\det C'=d^v$. The gcd of the minors of each order is
therefore a power of $d$. This gcd is the product of the corresponding
initial Smith factors, as is seen by taking Smith form: unimodular
operations preserve the gcd by multilinearity and invertibility.
Taking successive ratios shows that every Smith factor is a power
of $d$.

The smallest power of $d$ divisible by $N$ is $d^{t+1}$.
Consequently $v\ge h(t+1)$, and for $h\ge1$ we have
\[
 m'=v-1\ge ht+h-1.
\]
For $h=0$ the cost is positive. Equality $m'=ht$ thus requires
$h=1$ and $v=t+1$. The largest Smith factor then accounts for the
whole determinant, so the minors of order $v-1$ have gcd one.
As their nonzero absolute values are powers of $d$, one of these
minors is $\pm1$. Its matching cannot use a diagonal edge and must
therefore use all $v-1$ arcs. No two arcs have the same tail or
the same head. A connected oriented tree with this property is a
directed path.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:paths}]
Suppose first that $C$ is nonsingular. By the two lemmas,
\[
 m\ge t\,h(C)\ge kt.
\]
This estimate uses no upper bound on $m$. If $m=kt$, then $h(C)=k$
and each component containing an arc attains equality in
Lemma~\ref{lem:component-cost}. Thus $A$ consists of $k$ disjoint
signed paths of length $t$ and a possible zero block. In particular
$n\ge k(t+1)$. Ordering the vertices along each path and choosing
their signs successively makes every arc entry $-1$ by conjugation
with a signed permutation matrix. Conversely, the construction in
the proof of Theorem~\ref{thm:first} on $k$ disjoint blocks gives
exactly these paths, with arbitrary signs and order obtained by
undoing the conjugation.

If $C$ is singular, take a unit vector $u$ in its kernel. Then
$Au=-du$, so $m\ge d^2$. Equality forces $A$ to vanish on
$u^\perp$, by computing its squared Frobenius norm in an orthonormal
basis starting with $u$. Hence
\[
 A=-duu^{\mathsf T},\qquad \rank C=n-1,\qquad C^2=dC.
\]
For every integral vector $y$ in the real image of $C$ we have
$dy=Cy\in C\Z^n$. In Smith coordinates this inclusion says that
each nonzero Smith factor divides $d$. Since $N>d$, only the zero
factor is counted, and $h(C)=1$. By Lemma~\ref{lem:smith} a singular
$C$ at cost $d^2$ is therefore impossible for $k\ge2$.

Together the two cases give $F_k\ge\min\{d^2,kt\}$. For $k\ge2$,
equality requires $C$ nonsingular and hence $kt\le d^2$ and
$n\ge k(t+1)$. Conversely these conditions suffice by the path
construction. Since $\ceil{kq/b}\le kt$, equality in
Theorem~\ref{thm:all} for $k\ge2$ holds if and only if
\[
 n\ge k(t+1),\qquad \ceil{kq/b}=kt\le d^2.
\]
For $k=1$ the bounds coincide. If $t\ge d^2$, diagonal deletion
attains equality in every dimension; if $t<d^2$, equality holds
exactly when $n\ge t+1$ by the nonsingular case.
\end{proof}

\begin{corollary}\label{cor:profile}
For $0\le\epsilon<1/\sqrt n$, put
$j=\lfloor d^2 n\epsilon^2/t\rfloor$. If $j(t+1)\le n$, then
$R(\epsilon)=n-j$.
\end{corollary}
\begin{proof}
Every feasible corrected matrix is nonsingular, so its rank deficit
before correction is at most $j$ by Theorem~\ref{thm:paths}.
Use $j$ disjoint paths and pad with the identity.
\end{proof}

\section{The first drop in smaller dimensions}\label{sec:small}

Suppose throughout this section that $n\le t$. Write
\[
 r=q-b(n-1)\ge1,\qquad N=dM=2^r d^n.
\]
A singular lift below unit error now requires $\det C$ to be at least
twice $\det(dI_n)$. This gives a region where deleting a diagonal entry
is optimal. In the remaining region we give a finite formula, a shorter
test in dimension two, and a sharp limit as $b$ grows.

\subsection*{A finite formula and two exclusions}
Call a square matrix $X$ connected if the graph on its indices, with an
edge between distinct $i,j$ when $X_{ij}$ or $X_{ji}$ is nonzero, is
connected. Write $\nu_2(j)$ for the exponent of $2$ in a positive integer
$j$.

\begin{proposition}\label{prop:small-finite}
The value $F_1$ is the minimum of $d^2$ and the costs
$m_X=\norm{X-dI_s}_F^2<d^2$ of the following matrices. For $2\le s\le n$,
put $r_s=q-b(s-1)$. Take connected $X\in\Z^{s\times s}$ satisfying
\begin{equation}\label{eq:small-cofactor}
 \det X=jN,\qquad
 \text{some cofactor of $X$ is nonzero modulo $2^{1+\nu_2(j)}$},
\end{equation}
where $j$ is a positive integer with
$j2^{r_s}<(1+1/\sqrt{s})^s$.
For $\beta=(j2^{r_s})^{1/s}$ the search may be restricted further to
\[
 \norm{X-\beta dI_s}_F^2
      <\beta d^2\bigl(1-s(\beta-1)^2\bigr).
\]
\end{proposition}

\begin{proof}
Below unit error $\det C>0$, since $dI_n+xA$ stays nonsingular
for $0\le x\le1$. The same argument applies to each principal block.
A simultaneous permutation of rows and columns splits $C$ into its
connected blocks. If $C$ admits a singular lift, a primitive integral
kernel vector of that lift gives a null vector modulo $N$ with an odd
coordinate. Its restriction to the block containing that coordinate
still has this property. In Smith coordinates such a vector exists
exactly when $N$ divides the largest Smith factor, since unimodular
changes preserve nonvanishing modulo $2$. Thus that block alone admits
a singular lift by Lemma~\ref{lem:smith}. A block of order one cannot
qualify: its entry lies strictly between $0$ and $2d\le N$. Conversely,
we can pad any qualifying block by $dI_{n-s}$ at no extra cost.

For $X$ of order $s$ the product of the first $s-1$ Smith factors
equals the gcd of its cofactors. When $\det X=jN$, the last Smith factor
is divisible by $N$ precisely when this gcd has valuation at most
$\nu_2(j)$. This proves \eqref{eq:small-cofactor}.

Finally $\det X=(\beta d)^s$. The arithmetic--geometric mean inequality
on the squared singular values gives $\norm X_F^2\ge s\beta^2d^2$.
Consequently
\begin{align*}
 \beta m_X-\norm{X-\beta dI_s}_F^2
  &=(\beta-1)(\norm X_F^2-s\beta d^2)\\
  &\ge \beta s d^2(\beta-1)^2 .
\end{align*}
Since $m_X<d^2$, this proves both restrictions.
\end{proof}

The same norm estimate for the full matrix $C$, without any
connectedness condition, gives
\begin{equation}\label{eq:small-strip}
 \begin{cases}
 E_1=1,& 2^r\ge (1+1/\sqrt n)^n,\\
 E_1>\sqrt n(2^{r/n}-1),& 2^r<(1+1/\sqrt n)^n.
 \end{cases}
\end{equation}
Indeed, equality in the lower bound below unit error would require
$C=2^{r/n}dI_n$. But $2^{r/n}$ would then be a rational root of
$x^n-2^r$ strictly between $1$ and $2$.

There is also an exclusion that uses integrality. A connected block
$X$ has off-diagonal cost at least $s-1$, so
$\operatorname{tr}(X-dI_s)\le m_X-s+1$ by $x\le x^2$ on $\Z$.
Expanding $\norm X_F^2$ and applying the same lower estimate gives
\[
 (2d+1)m_X\ge 2d(s-1)+sd^2(2^{2r_s/s}-1).
\]
The right side decreases with real $s$ on $[1,n]$: its derivative is
\[
 2d+d^2\left[2^{2r_s/s}
       \left(1-\frac{2(q+b)\log 2}{s}\right)-1\right]<0
\]
since $(q+b)/s>b\ge1$ and $d\ge2$. Hence
\begin{equation}\label{eq:small-discrete}
 F_1\ge\min\left\{d^2,\,
  \ceil{\frac{2d(n-1)+nd^2(2^{2r/n}-1)}{2d+1}}\right\}.
\end{equation}

\subsection*{Dimension two}
For $n=2$ we have $q>b$, and \eqref{eq:small-strip} gives $E_1=1$
when $q\ge b+2$. Only $q=b+1$ remains.

\begin{theorem}\label{thm:small-two}
Let $n=2$ and $q=b+1$. Then $E_1<1$ exactly when $b\ge2$.
Moreover $F_1$ is the minimum of $d^2$ and the values
\begin{equation}\label{eq:small-objective}
 (T-d)^2+h^2-3d^2
\end{equation}
over integers $T,h$ satisfying
\begin{align*}
 |T-2\sqrt2\,d|&<4,\qquad 0\le h<\sqrt{20d},\\
 8&\nmid T^2+h^2,\qquad
 T^2+h^2-8d^2\ \text{is a sum of two integer squares}.
\end{align*}
This requires $O(\sqrt d)$ tests for representation by two squares.
\end{theorem}

\begin{proof}
The only possible positive determinant below unit error for a singular
lift is $2d^2$, since $4d^2>(1+1/\sqrt2)^2d^2$. In this case the
cofactor condition says that some entry is odd. Put
\[
 T=C_{11}+C_{22},\quad h=C_{12}-C_{21},\quad
 x=C_{11}-C_{22},\quad y=C_{12}+C_{21}.
\]
Transposition permits $h\ge0$. We have
$4\det C=T^2+h^2-x^2-y^2$, and expanding $\norm{C-dI_2}_F^2$
gives \eqref{eq:small-objective} when $\det C=2d^2$.

Given $x^2+y^2=T^2+h^2-8d^2$, reduction modulo $4$ lets us order
$x,y$ so that $x\equiv T$ and $y\equiv h$ modulo $2$, yielding integral
entries. If either $T$ or $h$ is odd, some entry is odd. Otherwise
$x,y$ are also even. When $T^2+h^2\equiv4\pmod8$, each pair has one
member $0$ and one $2$ modulo $4$; choose $x\not\equiv T\pmod4$.
When $8\mid T^2+h^2$, both $T,h$ are $0$ or both are $2$ modulo $4$.
Since $16\mid8d^2$, comparison modulo $16$ forces the same residues
for $x,y$, making all entries even. This proves the parity condition.

We next establish an upper bound that shortens the search. Write
$\gamma=2(\sqrt2-1)^2$. We claim
\begin{equation}\label{eq:small-cutoff}
 F_1<\gamma d^2+7d.
\end{equation}
For $d=2$ this follows by deletion, which is optimal: if $m<4$ and
$\det C=8$, then $16\le\norm C_F^2=8+4\operatorname{tr} A+m$ forces
both diagonal increments to be one. At most one off-diagonal entry
is nonzero, giving determinant $9$. For $d=4,8$ respectively, take
\[
 C=\begin{pmatrix}5&1\\-2&6\end{pmatrix},
 \qquad C=\begin{pmatrix}11&2\\2&12\end{pmatrix}.
\]
The costs are $10$ and $33$, both below $d^2$.

For $d\ge16$ put $T=\ceil{2\sqrt2\,d}$, $e=T\bmod 2$ and
$\Delta=\lfloor T^2/4\rfloor-2d^2$. Choose an integer $u\ge0$
minimizing $|z|$ for $z=\Delta-u(u+e)$, and set
\[
 C=\begin{pmatrix}
 \lfloor T/2\rfloor-u & 1\\
 z & \ceil{T/2}+u
 \end{pmatrix}.
\]
This gives determinant $2d^2$ and an odd entry. If $k$ is the
largest integer with $k(k+e)\le\Delta$, the gap to the next value is
$2k+1+e$. Thus
\[
 |z|\le k+(1+e)/2\le\sqrt{\Delta+e^2/4}+1/2,
 \qquad
 |h|\le 3/2+\sqrt{\sqrt2\,d+1/4}.
\]
In particular $h^2<3d$ for $d\ge16$. As $0<T-2\sqrt2\,d<1$,
the cost is less than
$\gamma d^2+2(2\sqrt2-1)d+1+3d<\gamma d^2+7d<d^2$.
This proves \eqref{eq:small-cutoff} and the criterion for $E_1<1$.

Finally let $\delta=T-2\sqrt2\,d$ for a minimizer below unit error.
Using $T^2+h^2\ge8d^2$ in \eqref{eq:small-objective} gives
$F_1\ge\gamma d^2-2d\delta$, so $\delta>-7/2$. Expanding instead
around $2\sqrt2\,d$ gives
\[
 2(2\sqrt2-1)d\delta+\delta^2+h^2<7d.
\]
Hence $\delta<7/(2(2\sqrt2-1))$ and $h^2<14\sqrt2\,d<20d$.
These are the asserted search bounds.
\end{proof}

For example, with $q=b+1$ the costs at $b=1,\ldots,5$ are
$4,10,33,98,409$. The script \texttt{small\_dimension.py} checks these
values both by Proposition~\ref{prop:small-finite} and by minimizing
over rows for each modular null vector normalized to have first
coordinate one. The count of two-square tests in
Theorem~\ref{thm:small-two} does not include the cost of each test.

\subsection*{The limiting boundary}
The strict inequality in \eqref{eq:small-strip} need not allow an
error below one at a given $b$, as the case $n=2$, $b=1$, $q=2$
shows. It does allow one on all sufficiently fine grids when $n,r$
are fixed.

\begin{theorem}\label{thm:small-limit}
Fix positive integers $n,r$ and put $q=b(n-1)+r$ and $\alpha=2^{r/n}$.
Then
\[
 \lim_{b\to\infty}E_1(n;b,q)=\min\{1,\sqrt n(\alpha-1)\}.
\]
If $\sqrt n(\alpha-1)<1$, then
\[
 E_1(n;b,q)^2=n(\alpha-1)^2+O_{n,r}(d^{-1/2}).
\]
For $n=2$ in this range the remainder is $O(d^{-1})$.
\end{theorem}

\begin{proof}
By \eqref{eq:small-strip} only $\sqrt n(\alpha-1)<1$ needs proof,
and then $n\ge2$. The assertion for $n=2$ follows from
\eqref{eq:small-cutoff}. In general we construct an integral matrix $C$
with
\begin{equation}\label{eq:small-target}
 \det C=N,\qquad \rank_{\mathbb F_2}(C\bmod 2)=n-1,\qquad
 C/d=\alpha I_n+O_{n,r}(d^{-1/4}).
\end{equation}
The rank condition supplies an odd cofactor, so $C$ admits a singular
lift. For $Y=C/d-\alpha I_n$ the equality
$\det(\alpha I_n+Y)=\alpha^n$ implies
$\operatorname{tr}Y=O_{n,r}(\norm Y_F^2)$ by expansion at $Y=0$.
Consequently
\[
 \norm{C/d-I_n}_F^2
 =n(\alpha-1)^2+2(\alpha-1)\operatorname{tr}Y+\norm Y_F^2
 =n(\alpha-1)^2+O_{n,r}(d^{-1/2}).
\]

We first approximate the scalar matrix while preserving its determinant.
Set $a_1=\cdots=a_{n-1}=\alpha$, $a_n=\alpha^{1-n}$ and
$\ell_i=a_{i+1}$ for $i<n$. Let $L$ be unit lower bidiagonal with
$L_{i+1,i}=\ell_i$. Define a unit upper triangular matrix $V$ by its
rows, starting at the bottom:
\[
 v_n=e_n^{\mathsf T},\qquad
 v_i=e_i^{\mathsf T}-v_{i+1}/\ell_i\quad(i<n).
\]
The rows of $LV$ are $v_1,\ell_1 e_1^{\mathsf T},\ldots,
\ell_{n-1}e_{n-1}^{\mathsf T}$. Subtracting
$(v_1)_i/\ell_i$ times row $i+1$ from row one for each $i<n$
amounts to multiplying on the left by a unit upper triangular matrix
$U$. Since $(v_1)_n=(-1)^{n-1}/\prod_{i<n}\ell_i=(-1)^{n-1}a_1$,
\[
 ULV=\operatorname{diag}(a_1,\ldots,a_n)P
\]
for a signed cyclic permutation matrix $P$ of determinant one.

Take $\lambda=2^{\lfloor(b-1)/4\rfloor}$ and $H=\lambda^3$.
Round the strictly triangular entries of $U,L,V$ to the nearest
multiples of $1/\lambda$, obtaining $U',L',V'$. Put
\[
 D=U'L'V'P^{-1}\operatorname{diag}(1,\ldots,1,2^r).
\]
The rounded factors still have determinant one, so $\det D=2^r$.
Also $HD$ is integral and $D=\alpha I_n+O_{n,r}(\lambda^{-1})$,
since only three fixed triangular factors were rounded.

It remains to obtain the rank condition in \eqref{eq:small-target}.
Choose unimodular integral $W$ so that $R=W(HD)$ is lower triangular
with positive diagonal and $0\le R_{ij}<R_{jj}$ for $i>j$.
This is row Hermite reduction, taking pivots from right to left.
Then $R=L_0\operatorname{diag}(R_{11},\ldots,R_{nn})$, with $L_0$
unit lower triangular and its entries bounded by one. The inverse of
$L_0$ is a finite geometric sum in its strictly lower part. Hence
$\norm{R^{-1}}_F=O_n(1)$ and
$\norm{W^{-1}}_F=\norm{HD R^{-1}}_F=O_{n,r}(H)$.

Let $J$ have ones immediately below the diagonal and zeros elsewhere.
Set
\[
 C=dD+W^{-1}J,\qquad WC=(d/H)R+J.
\]
Since $d/H$ is an even integer, $C$ is integral and $WC$ reduces to
$J$ modulo $2$. Adding $J$ leaves the diagonal of the lower triangular
matrix $(d/H)R$ unchanged, so $\det C=\det(dD)=N$. Finally,
$\lambda^{-1}+H/d=O(d^{-1/4})$, proving \eqref{eq:small-target}.
\end{proof}

\section{The second loss of rank}\label{sec:two-loss}

Two disjoint paths cost $2t$ squared grid steps, and two diagonal
deletions cost $2d^2$. We prove that the cheaper construction is optimal whenever
there is room for it, even above unit error.

\begin{theorem}\label{thm:second}
For every $n\ge2$,
\[
 F_2\ge 2\min\{t,d^2\}.
\]
Equality holds if and only if $n\ge2(t+1)$ or $t\ge d^2$.
When $t<d^2$, equality requires the error matrix $A$ to consist
of two disjoint signed paths of length $t$ and a possible zero block.
\end{theorem}

Throughout this section $\log$ denotes the natural logarithm.
By Lemmas~\ref{lem:smith} and~\ref{lem:component-cost}, a nonsingular
$C$ with $h(C)\ge2$ costs at least $2t$. It remains to consider
\begin{equation}\label{eq:second-case}
 C=dI_n+A\text{ singular},\qquad h(C)\ge2,\qquad m<2d^2.
\end{equation}
The sum of the squared moduli of the eigenvalues of $A$, counted
with algebraic multiplicity, is at most $m$ by Schur triangularization.
Thus $-d$ is a simple eigenvalue. Choose primitive integral right
and left kernel vectors $u,v$ of $C$, with $c=v^{\mathsf T}u>0$.
Indeed $\ker C$ and $W=\operatorname{im} C=\ker v^{\mathsf T}$ are
complementary by simplicity. Set $P=uv^{\mathsf T}/c$, the projection
onto $\ker C$ along $W$. In orthonormal coordinates starting with
$u/\norm u_2$, write
\begin{equation}\label{eq:second-block}
 A=\begin{pmatrix}-d&w\\0&R\end{pmatrix},
 \qquad S=m-d^2=\norm w_2^2+\norm R_F^2.
\end{equation}
The lower block represents the map induced on the quotient by $\ker C$,
so it is similar to $A|_W$.

Let $g_1,g_2$ be the two largest monic invariant factors of $A|_W$
over $\mathbb Q$, ordered by $g_2\mid g_1$ and padded with $1$ if
necessary. Here we use the rational structure on $W$ given by
$L=W\cap\Z^n$. Since $A$ preserves $L$, the invariant factors are
integral by Gauss's lemma. In particular $g_1$ is the minimal
polynomial of $R$, and $g_1(-d)\ne0$. Write $\nu$ for the exponent
of $2$ in a nonzero integer and let $a$ be the largest such exponent
among the nonzero Smith factors of $C$. There is just one zero factor,
so
\begin{equation}\label{eq:second-a}
 a\ge b+q>bt.
\end{equation}

\begin{lemma}\label{lem:second-denominators}
Under \eqref{eq:second-case},
\[
 a\le\nu(g_1(-d)),\qquad
 a+\nu(c)\le\nu(g_1(-d)g_2(-d)).
\]
\end{lemma}
\begin{proof}
The finite group $G=L/CL$ maps onto $L/C\Z^n$, whose invariant
factors are the nonzero Smith factors of $C$. The kernel is cyclic:
\[
 C\Z^n/CL\simeq\Z^n/(L+\Z u)\simeq\Z/c\Z,
\]
where the last isomorphism uses the surjection $v^{\mathsf T}$ onto
$\Z$. Lift an element of order $2^a$ from the quotient. Its lift
generates a cyclic subgroup of order divisible by $2^a$; adjoining
a generator of the kernel gives a subgroup of order $2^a c$.
The valuation of the order of a subgroup generated by $j$ elements
is at most the sum of the $j$ largest Smith valuations of $C|_L$,
padding by zeros. Indeed, in the $2$-primary part, the number of
cyclic factors of order at least $2^i$ is the dimension of the
subspace killed by $2$ in the image of multiplication by $2^{i-1}$.
For the subgroup this dimension is at most $j$ and at most the
corresponding dimension for $G$. Sum over $i\ge1$.

To bound those sums for $j=1,2$, put $s=\dim W$ and take an
integral basis of $L$. In the polynomial matrix $xI_s-A|_W$,
each minor of order $s-j$ is divisible by the product of the
smallest $s-j$ monic invariant factors, first over $\mathbb Q[x]$
by Smith form and then over $\Z[x]$ by monicity. Evaluate at $-d$.
Dividing the absolute determinant by the gcd of the minors shows
that the product of the largest $j$ Smith factors of $C|_L$ divides
$|\prod_{i=1}^j g_i(-d)|$. For $j\ge s$ this follows directly
from the determinant. This proves both estimates.
\end{proof}

Write $g_1=x^\ell f_0$ with $f_0(0)\ne0$. We call the case
\begin{equation}\label{eq:second-main}
 \ell=0\quad\text{or}\quad
 \bigl(\ell\ge1\text{ and }\nu(c)\le\nu((g_1/x)(-d))\bigr)
\end{equation}
the main case. Set
\[
 h=\deg g_1-1,\qquad \delta=S-h,\qquad
 e=u/\norm u_2,\qquad Y=A+dee^{\mathsf T}.
\]
Thus $\norm Y_F^2=S$ and $Ye=0$. For $z\ge0$ put
\[
 \psi(z)=
 \begin{cases}z&0\le z\le1,\\1+\log z&z>1,\end{cases}
 \qquad \phi(z)=z-\psi(z).
\]
Both functions are nonnegative and nondecreasing.
The next lemma counts how many squared singular values can exceed
one by a given amount. It also controls the eigenvalues outside
one cyclic subspace of largest dimension.

\begin{lemma}\label{lem:second-polynomial}
Assume \eqref{eq:second-main}. Let $\beta_i$ be the squared singular
values of $Y$, and let $\mathcal D$ be the multiset of roots of
$\det(xI-R)/g_1(x)$. Then
\[
 \sum_i\phi(\beta_i)\le\delta,\qquad
 \sum_{\lambda\in\mathcal D}|\lambda|^2\le\delta.
\]
In particular $\delta\ge0$. If $\delta=0$ then $|f_0(0)|=1$.
\end{lemma}
\begin{proof}
For a dense set of unit vectors $y$, the cyclic space spanned by
$y,Ry,\ldots,R^h y$ has dimension $h+1$. Indeed, rational canonical
form gives one such vector for $A|_W$, hence also for $R$ by
similarity, and a corresponding maximal minor is a nonzero
homogeneous polynomial in $y$. This space is invariant since
$g_1(R)=0$. In an orthonormal basis starting with this space, write
\[
 R=\begin{pmatrix}T&*\\0&T'\end{pmatrix}.
\]
The minimal and characteristic polynomials of $T$ both equal $g_1$.
Thus $T'$ has eigenvalue multiset $\mathcal D$, independent of $y$.
Let $\tau_i$ be the squared singular values of $T$ in decreasing order.

We claim that along a sequence of such vectors,
\begin{equation}\label{eq:second-psi}
 \liminf\sum_i\psi(\tau_i)\ge h-\log(1+\norm w_2^2/d^2).
\end{equation}
If $\ell=0$, then $|\det T|=|g_1(0)|\ge1$; use
$\psi(z)\ge1+\log z$ for $z>0$ and sum over all $h+1$ terms.
Otherwise put $p=g_1/x$. Since $g_1(A)=g_1(-d)P$ is integral
and $u,v$ are primitive, $c\mid d p(-d)$. By
\eqref{eq:second-main} and $d=2^b$, we obtain $c\mid p(-d)$.
Thus
\[
 Q=p(A)-p(-d)P
\]
is integral in the original coordinates. It vanishes on $u$, has
lower right block $p(R)\ne0$ by minimality, and satisfies $AQ=0$.
By \eqref{eq:second-block} its upper right block is $wp(R)/d$.
Writing $\norm{\cdot}_{\mathrm{op}}$ for the Euclidean operator norm,
we have
\[
 1\le\norm Q_{\mathrm{op}}
 \le(1+\norm w_2^2/d^2)^{1/2}\norm{p(R)}_{\mathrm{op}}.
\]
Choose a sequence of the above cyclic unit vectors tending to a
unit vector attaining $\norm{p(R)}_{\mathrm{op}}$. Since $g_1=xp$,
the characteristic polynomial identity for the adjugate gives
$p(T)=(-1)^h\operatorname{adj}(T)$. By singular value decomposition,
\[
 \norm{p(R)y}_2^2\le\norm{p(T)}_{\mathrm{op}}^2
 =\prod_{i=1}^h\tau_i.
\]
The product is positive because $T$ is cyclic of nullity one;
for $h=0$ it is the empty product. Applying
$\psi(z)\ge1+\log z$ to these $h$ terms proves
\eqref{eq:second-psi}.

Since $\norm T_F^2\ge\sum_i\psi(\tau_i)$, Schur triangularization
of $T'$ gives, along the same sequence,
\[
 \sum_{\lambda\in\mathcal D}|\lambda|^2
 \le S-\norm w_2^2-\liminf\norm T_F^2
 \le S-h=\delta.
\]
Let $\rho_i$ be the eigenvalues of $R^{\mathsf T}R$ in decreasing
order. The singular values of a restriction do not exceed those
of the original map term by term, so $\rho_i\ge\tau_i$ for
$i\le h+1$. Apart from one zero, the $\beta_i$ in decreasing order
are the eigenvalues of $R^{\mathsf T}R+w^{\mathsf T}w$ by
\eqref{eq:second-block}. Thus $\beta_i\ge\rho_i$ and
$\sum_i(\beta_i-\rho_i)=\norm w_2^2$, padding with zeros.
All these quantities $\beta_i,\rho_i$ lie in $[0,S]\subset[0,d^2]$,
where $\psi'\ge1/d^2$. Consequently
\[
 \sum_i\psi(\beta_i)
 \ge\sum_i\psi(\rho_i)+\norm w_2^2/d^2
 \ge h-\log(1+\norm w_2^2/d^2)+\norm w_2^2/d^2\ge h.
\]
Subtract from $\sum_i\beta_i=S$ to obtain the first assertion.
If $\delta=0$, all $\beta_i\le1$, so $\norm R_{\mathrm{op}}\le1$.
All roots of $f_0$ have modulus at most one, and their product
has nonzero integral absolute value, proving the last assertion.
\end{proof}

Remove the factors $x$ and $x-1$ from $g_1$:
\[
 g_1=x^\ell(x-1)^z f,\qquad f(0)f(1)\ne0,
 \qquad j=\deg f,\qquad T_f=\sum_{f(\lambda)=0}\lambda.
\]
Roots are counted with multiplicity. The factor $x-1$ contributes
nothing to $\nu(g_1(-d))$. To bound $T_f$ we use the integrality
of the rows of $A$ with positive diagonal entries.

\begin{lemma}\label{lem:second-trace}
In the main case, for $d\ge4$ and $\delta\ge1$,
\[
 T_f\le d+\delta+\frac43(4\delta+\log d)+\frac13.
\]
\end{lemma}
\begin{proof}
Write $\chi=1$ if $z>0$, and $\chi=0$ otherwise.
The nonzero roots in $\mathcal D$ have product of absolute value
at least one: divide the monic integral polynomial defining
$\mathcal D$ by its full power of $x$. Hence their number is at
most $\sum_{\lambda\in\mathcal D}|\lambda|^2\le\delta$ by the
arithmetic--geometric mean inequality. Their sum has absolute
value at most $\delta$ by Cauchy--Schwarz. Since the restriction
$T$ in the previous proof is cyclic, its eigenspace at $1$ has
dimension $\chi$, even if $z>1$. The block form with $T'$ thus gives
\[
 \dim\ker(A-I)\le\chi+\delta,\qquad
 T_f\le d+\operatorname{tr}A+\delta-\chi.
\]

Put $J=\{i:A_{ii}\ge1\}$, $k'=|J|$, $s=\sum_{i\in J}A_{ii}$,
and denote row restriction to $J$ by a subscript $J$. Let
\[
 E=(A-I)_J,\qquad x_0=\norm{e_J}_2^2,\qquad
 y_0=\norm{Y_J}_F^2-k'.
\]
The rank of $E$ is at least $k'-\chi-\delta$ by the nullity bound.
Since $Ae=-de$ and $Ye=0$, we have
\[
 \norm{Ee}_2^2=(d+1)^2x_0,\qquad
 \norm E_F^2=y_0+d^2x_0-2(s-k').
\]
The product of the positive squared singular values of the integral
matrix $E$ is at least one, by Cauchy--Binet applied to the maximal
nonzero minors. Their sum is at least the rank plus
$\phi(\norm{Ee}_2^2)$: sum $u-1-\log u\ge0$ over those values
$u$, keeping the largest term in singular value order if
$\norm{Ee}_2^2>1$. This also holds if $E=0$. Consequently
\[
 k'-\chi-\delta\le y_0-2(s-k')+\log d.
\]
Indeed, with $a_0=d^2/(d+1)^2$, the maximum of
$a_0 u-\phi(u)$ over $u\ge0$ occurs at $1/(1-a_0)$ and equals
$\log((d+1)^2/(2d+1))\le\log d$.

The squared singular values of $Y_J$ do not exceed those of $Y$
term by term. The tangent inequality for $\phi$ at $3/2$ reads
\[
 u-1\le 3\phi(u)+3\log(3/2)-1\qquad(u\ge0).
\]
Summing over $k'$ squared singular values, including zeros, and
using Lemma~\ref{lem:second-polynomial} yields
$y_0\le3\delta+(3\log(3/2)-1)k'$. Combining the two estimates
and using $k'\le s$ gives
\[
 \bigl(2-3\log(3/2)\bigr)s\le 4\delta+\chi+\log d.
\]
Now $2-3\log(3/2)>3/4$, $\operatorname{tr}A\le s$ and
$\chi\le1$. The claimed trace estimate follows.
\end{proof}

\begin{lemma}\label{lem:second-main-bound}
Under \eqref{eq:second-main}, $S\ge t$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:second-polynomial}, $\delta$ is a nonnegative
integer. If $\delta=0$ then $|f_0(0)|=1$, so
$\nu(g_1(-d))=b\ell\le b(S+1)$. This also holds for $d=2$
regardless of $\delta$: then $S\le3$ and the nonzero roots of
$g_1$ have squared moduli summing to at most $3$. If their number
is $i>0$, their product has absolute value at most
$(3/i)^{i/2}<2$ for $1\le i\le3$, and $i\le3$ by integrality
of the product and the arithmetic--geometric mean inequality.

Suppose now $d\ge4$ and $\delta\ge1$. We show that
\begin{equation}\label{eq:second-f}
 \log\frac{|f(-d)|}{d^j}<\delta\log d+\log 2.
\end{equation}
The roots of $f$ satisfy $\sum|\lambda|^2\le S$ by Schur
triangularization of $R$, so $j\le S$ by $|f(0)|\ge1$.
For $d=4$, the inequality $|f(1)|\ge1$ gives
$\sum|1-\lambda|^2\ge j$, whence $2T_f\le\sum|\lambda|^2\le S$.
Pad the $j$ numbers $|1+\lambda/d|^2$ with $S-j$ ones. Their
arithmetic mean is at most $1+1/d+1/d^2$, so
\[
 \frac{|f(-d)|^2}{d^{2j}}\le(21/16)^{15}<64,
\]
which proves \eqref{eq:second-f}.

For $d\ge8$, apply $\log u\le u-1$ to $|1+\lambda/d|^2$
and sum. Lemma~\ref{lem:second-trace} gives
\[
 \log\frac{|f(-d)|}{d^j}
 \le\frac{T_f}{d}+\frac{S}{2d^2}
 <\frac32+\frac{19\delta+4\log d+1}{3d}.
\]
The last expression decreases with $d$ and has slope
$19/(3d)<\log d$ in $\delta$. At $d=8$, $\delta=1$, it is
less than $2.7<\log16$, using $0.69<\log2<0.70$.
This proves \eqref{eq:second-f} throughout the stated range.

Since $\nu(f(-d))$ is integral, \eqref{eq:second-f} gives
$\nu(f(-d))\le b(j+\delta)$. Hence in every case
\[
 bt<a\le\nu(g_1(-d))\le b(\deg g_1+\delta)=b(S+1)
\]
by \eqref{eq:second-a} and Lemma~\ref{lem:second-denominators}.
It follows that $S\ge t$.
\end{proof}
\begin{lemma}\label{lem:second-estimates}
With $r=\rank R$, one has
\[
 r\le S+2\log d,\qquad
 \deg g_2\le 1+r/2,\qquad
 \log|g_i(-d)|\le (\deg g_i)\log d+S/d\quad(i=1,2).
\]
If $x\nmid g_1$, then $\deg g_1\le S$.
\end{lemma}
\begin{proof}
By \eqref{eq:second-block}, $\rank A=r+1$. Let
$\sigma_0\ge\cdots\ge\sigma_r>0$ be its positive singular values.
Their product is at least one: its square is the sum of the squares
of the maximal nonzero minors by Cauchy--Binet. Since $\sigma_0\ge d$,
\[
 0\le\sum_{i=0}^r\log\sigma_i^2
 \le 2\log d+(\sigma_0^2-d^2)+\sum_{i=1}^r(\sigma_i^2-1)
 =2\log d+S-r.
\]
Each nonconstant invariant factor of degree $j$ contributes at least
$j-1$ to the rank in rational canonical form. Since $g_2\mid g_1$,
this gives $r\ge2(\deg g_2-1)$.

The nonzero roots $\lambda$ of $g_i$, with multiplicity, have
product of absolute value at least one, by removing the factors of
$x$ and using integrality. Their number is therefore at most
$\sum_\lambda |\lambda|^2$ by the arithmetic--geometric mean
inequality, and this sum is at most $\norm R_F^2\le S$ by Schur
triangularization. This gives the last assertion for $g_1$. Also
$\sum_\lambda|\lambda|\le S$ by Cauchy--Schwarz. The estimate
for $\log|g_i(-d)|$ follows by using
$|d+\lambda|\le d\exp(|\lambda|/d)$ on each root.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:second}]
Suppose \eqref{eq:second-case} holds. In the main case,
Lemma~\ref{lem:second-main-bound} gives $m\ge d^2+t$. In the
remaining case $\nu(c)>\nu((g_1/x)(-d))=\nu(g_1(-d))-b$.
Lemma~\ref{lem:second-denominators} then gives
$a<b+\nu(g_2(-d))$. For $d\ge4$, Lemma~\ref{lem:second-estimates}
yields
\[
 t<1+\deg g_2+\frac{S}{d\log d}
 \le2+\frac S2+\log d+\frac{S}{d\log d}.
\]
Since $S<d^2$, we obtain
\[
 2t<S+4+2\log d+\frac{2d}{\log d}<S+d^2=m.
\]
The last inequality holds at $d=4$ and persists because
$4/d^2$, $(\log d)/d^2$ and $1/(d\log d)$ decrease for $d\ge4$.

For $d=2$, we have $|f_0(0)|=1$ as shown in the proof of
Lemma~\ref{lem:second-main-bound}. Write $g_2=x^{\ell_2}f_2$ with
$f_2(0)\ne0$. Since $g_2\mid g_1$, we also have $|f_2(0)|=1$.
Thus $bt<a\le b\ell$ and $a<b(1+\ell_2)$, giving
$\ell\ge t+1$ and $\ell_2\ge t$. Rational canonical form gives
$r\ge\ell+\ell_2-2\ge2t-1$, so Lemma~\ref{lem:second-estimates}
implies $m\ge d^2+2t-1-2\log d>2t$.

In particular a singular $C$ always costs at least
$2\min\{t,d^2\}$ and costs strictly more than $2t$ when $t<d^2$.
For nonsingular $C$, Lemmas~\ref{lem:smith} and~\ref{lem:component-cost}
give $m\ge2t$, with equality only for the two stated paths.
They require $n\ge2(t+1)$ and are attainable by the construction
of Theorem~\ref{thm:first} on disjoint blocks. When $t\ge d^2$,
two diagonal deletions attain $2d^2$ for every $n\ge2$.
\end{proof}

\section{A finite formula in all dimensions}\label{sec:frames}

The dimension conditions for disjoint paths concern attainment of the
lower bounds. When there are too few coordinates for those paths one
can still eliminate both the unbounded lift and the rank constraint.
This gives an exact finite recurrence for the cost, at the price of
enumerating a large set of residue vectors.

Write $G=(\Z/N\Z)^k$ and let $X$ range over $n$-tuples of rows
$x_i\in G$ whose first $k$ rows are the coordinate vectors. The last
$n-k$ rows need only range over multisets, listed in any fixed order.
For each such $X$, put $D_0(0)=0$ and $D_0(y)=+\infty$ for $y\ne0$.
Recursively set
\begin{equation}\label{eq:rec}
 D_j(y)=\min_{a\in\Z,\, |a|\le d}
       \{D_{j-1}(y-a x_j)+a^2\},\qquad 1\le j\le n .
\end{equation}

\begin{proposition}\label{prop:frame}
For all $1\le k\le n$,
\[
 F_k=\min_X\sum_{i=1}^n D_n(-d x_i).
\]
The minimum runs over $\binom{N^k+n-k-1}{n-k}$ multisets.
\end{proposition}
\begin{proof}
A rank deficit of at least $k$ gives an integral kernel frame as in
Proposition~\ref{prop:levels}. Reduce it modulo $N$. Some $k$ rows
form a matrix of odd determinant. Permuting coordinates simultaneously
and multiplying the frame on the right by the inverse of those rows
modulo $N$ gives the required first $k$ rows. Permuting the remaining
coordinates preserves cost. For a fixed frame the condition on row $i$
of the error is precisely $\sum_j A_{ij}x_j=-dx_i$ in $G$.
Its minimum squared cost is at most $d^2$, by taking $A_{ii}=-d$
alone. Thus no entry of magnitude greater than $d$ is needed.
Induction on $j$ in \eqref{eq:rec} minimizes the sum of squares for
each prescribed partial sum. The rows can be chosen independently.

Conversely choose integral representatives of $X$ with the first $k$
rows exactly $I_k$. The minimizing rows give $C=dI_n+A$ with
$CX\equiv0\pmod N$. If $J=[I_k\ 0]$, the integral matrix
$C-(CX)J$ is congruent to $C$ modulo $N$ and annihilates $X$
over the integers. It gives the required raw matrix after division
by $d$. This argument also applies to singular $C$.
\end{proof}

For example, the recurrence gives $F_2(3;2,1)=9$, compared with
$F_2(4;2,1)=2$. A witness for the former is
\[
 dZ=\begin{pmatrix}4&8&-2\\-2&-4&1\\-8&-16&4\end{pmatrix},
 \qquad
 A=\begin{pmatrix}0&0&-2\\-2&0&1\\0&0&0\end{pmatrix}.
\]
Here is a short proof of the lower bound for order three. Normalize
a frame as above, with third row $(x,y)$ modulo eight, and write the
first two rows of $A$ as $(u,v,a)$ and $(w,z,c)$. They satisfy
\[
 u+ax\equiv z+cy\equiv4,\qquad v+ay\equiv w+cx\equiv0\pmod8 .
\]
If $c$ is odd then $cu-aw\equiv4$; if $a$ is odd then
$az-cv\equiv4$. In either case Cauchy--Schwarz gives
\[
 16\le(a^2+c^2)(u^2+v^2+w^2+z^2).
\]
At cost at most eight the two factors must both equal four,
impossible with an odd entry in the first pair. If $a,c$ are even,
neither can be zero at this budget, since the corresponding diagonal
entry would be $4$ modulo eight. Thus $a,c=\pm2$ and $u=v=w=z=0$.
But then $ax\equiv4$ and $cx\equiv0$ are incompatible. The program
\texttt{frame\_cost.py} independently checks this minimum by enumerating
rank-one outer products modulo eight.

\section{Verification and scope}\label{sec:verification}

The accompanying Lean~4.34.1 development uses a pinned revision of
Mathlib. It proves the stated bounds and characterizations for the
real matrix model in \eqref{eq:model}. An \texttt{IsLeast} statement
includes attainment as well as the lower bound. The table gives
selected declarations in the \texttt{ATG} namespace.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declaration\\
\midrule
Theorems~\ref{thm:first} and~\ref{thm:all} &
 \texttt{first\_rank\_drop}, \texttt{rank\_loss\_bound}\\
Theorem~\ref{thm:paths}, paths &
 \texttt{signedPaths\_iff}, \texttt{path\_rigidity\_real}\\
Theorem~\ref{thm:paths}, equality &
 \texttt{first\_rank\_drop\_iff}, \texttt{path\_equality\_iff}\\
Equality in Theorem~\ref{thm:all} & \texttt{determinant\_equality\_iff}\\
Proposition~\ref{prop:levels} and the example &
 \texttt{two\_levels\_bound}, \texttt{six\_exact}\\
Corollary~\ref{cor:profile} & \texttt{inverse\_profile}\\
Proposition~\ref{prop:small-finite} and \eqref{eq:small-discrete} &
 \texttt{small\_search}, \texttt{small\_discrete}\\
Theorem~\ref{thm:small-two} & \texttt{small\_two\_exact}\\
Theorem~\ref{thm:small-limit} & \texttt{small\_limit}, \texttt{small\_rate\_capped}, \texttt{small\_two\_rate}\\
Theorem~\ref{thm:second} & \texttt{second\_rank\_bound}, \texttt{second\_rank\_drop}\\
Theorem~\ref{thm:second}, rigidity & \texttt{second\_rank\_paths\_iff}\\
Proposition~\ref{prop:frame} and the example & \texttt{frame\_minimum}, \texttt{frame\_example}\\
\bottomrule
\end{tabular}
\end{center}

Some proofs take a different route in Lean. For example, the formal
proof of Theorem~\ref{thm:paths} works directly with the binary solution
space in Lemma~\ref{lem:smith}. It uses a selected minor and Cramer's
rule to bound its dimension. In Theorem~\ref{thm:small-limit}, successive
halvings of dependent column sums modulo two give a bounded triangular
perturbation in place of Hermite reduction. For Theorem~\ref{thm:second},
a polynomial divided-difference identity gives the two divisibilities
needed from Lemma~\ref{lem:second-denominators}.

The supplement includes a statement and axiom audit and instructions
for kernel replay. The proofs use only the standard axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The Python computations are independent checks, not premises of any
formal result. Historical comparisons and claims in other papers are
outside the verification.

The finite formulas leave open a simpler expression for the costs
when the optimal paths do not fit. For $k\ge3$ the argument for
nonsingular $C$ does not decide whether singular $C$ can improve on
both $k$ paths and $k$ deletions above unit error.

\section*{Use of AI tools}
OpenAI Codex, including GPT-6.3 Astra agents, assisted with literature
searches, development and review of the mathematical arguments,
programming, Lean formalization, and drafting and revising the manuscript.
The author directed the work and takes responsibility for the manuscript.

\section*{Data availability}
The supplement contains the article source, Lean proofs, dependency
manifest, theorem index, replay instructions, and three reproduction
scripts with their outputs. No external data are needed.

\def\bibliofont{\normalfont\normalsize}


\begin{thebibliography}{99}
\raggedright
\bibitem{feng}
P.~Feng. \clink{2612.21913v1}{Arithmetic tensor geometry and the cost of
sharing information}. Preprint, arXiv:2612.21913v1 (2026).

\bibitem{hata}
Hatakuwatsuki. \href{https://github.com/Hatakuwatsuki/lean-two-error-rank/tree/87c1bed5f1bc97c7a3e446f2c1b40e106a17e2b6}{Two-error rank bounds in Lean 4}.
Lean source, revision \texttt{87c1bed} (2026).

\bibitem{atg}
OpenAI. \href{https://github.com/openai/math/tree/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Arithmetic-tensor-geometry-December-11-2026}{Arithmetic tensor geometry}.
OpenAI Math Release, 11 December 2026 edition, preprint.

\bibitem{pull}
A.~R. Pullagurla. \dlink{10.5281/zenodo.25135691}{The minimum flattening
rank under a small error and a 2-adically divisible error: exact values
in an error window, the limiting law, and simultaneous attainment
across cuts}. Preprint, 13 December 2026, doi:10.5281/zenodo.25135691.

\bibitem{pull2}
A.~R. Pullagurla. \dlink{10.5281/zenodo.25181257}{Two-error ordinary tensor
rank of $D_h(n)$ and $\langle2,2,2\rangle$, composite-denominator
simultaneous cuts, Dedekind $\mathcal O_K$ Steinitz obstructions, and
Ring-MPC / modulo-ADC thresholds (computer-assisted)}.
Preprint, 14 December 2026. \dlink{10.5281/zenodo.25181257}{doi:10.5281/zenodo.25181257}.

\bibitem{huang}
\href{https://github.com/huangliangmengdie/two-error-rank-bounds/tree/3ae9e7e28a8e79adeea21da1dea2c2b0605bc261}{Rank bounds with a norm error and a divisible error}.
Preprint and Lean source, revision \texttt{3ae9e7e} (2026).

\bibitem{smith}
I.~W. Smith. \href{https://github.com/smithian/atg/blob/d3627dc4955962771de0aea29fcc85d95ea791c7/ATG/Tier3/TwoErrorMatrix.lean}{TwoErrorMatrix.lean}, in
\emph{Crofton Tensor Geometry}. Lean source, revision \texttt{d3627dc} (2026).
\end{thebibliography}
\end{document}